\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=154mm,hcentering,vmargin=27mm]{geometry}
\usepackage{amsmath,amssymb}
\usepackage{microtype}
\usepackage[dvipsnames]{xcolor}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={A positive operator on L2[0,1] without nontrivial closed invariant subspaces},
  pdfsubject={The invariant subspace problem for positive operators on Banach lattices}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Iu}{\mathcal I_1}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\leanrepo}{https://github.com/pedrotradacete/InvariantSubspacePositiveOperators}
\newcommand{\leanref}[3]{%
  \href{\leanrepo/blob/21ec47f78f06dbf49dffd71a0822d67b386880db/#1\#L#2}{%
    \textcolor{RedOrange}{\textnormal{{\scriptsize\(\boldsymbol{\forall}\)}\,\texttt{\detokenize{#3}}}}}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\spanop}{span}

\title[Positive operators and invariant subspaces]{A positive operator on \(L^2[0,1]\) without nontrivial closed invariant subspaces}

\author[P. Tradacete]{Pedro Tradacete}
\address{Instituto de Ciencias Matem\'aticas (CSIC-UAM-UC3M-UCM)\\
Consejo Superior de Investigaciones Cient\'ificas\\
C/ Nicol\'as Cabrera, 13--15, Campus de Cantoblanco UAM\\
28049 Madrid, Spain.}
\email{pedro.tradacete@icmat.es}

\date{Draft of 6 December 2026}

\begin{document}
\begin{abstract}
A positive quasinilpotent contraction is constructed on \(L^2[0,1]\), with
Lebesgue measure and its usual order, for which every nonzero vector is
cyclic. Its restriction to the real space has the same property. This
disproves the conjecture of Abramovich and Aliprantis that every positive
operator on a Banach lattice of dimension greater than two has a
nontrivial closed invariant subspace. The construction uses a positive
companion matrix which allows a single polynomial to approximate prescribed
polynomials of a nilpotent operator on two disjoint copies of its space.
\end{abstract}
\maketitle

\section{Introduction}

Let \(E\) be a Banach lattice. A bounded linear operator \(T\) on \(E\) is
\emph{positive} if \(Tx\geq0\) whenever \(x\geq0\). If \(E\) is separable
and infinite-dimensional, does positivity already imply that
\(T(M)\subseteq M\) for some closed linear subspace
\(\{0\}\subsetneq M\subsetneq E\)? Troitsky traces the question on
\(\ell^1\) to the 1993 paper of Abramovich, Aliprantis and Burkinshaw
\cite{atomic,troitsky}. In their 1998 survey the three authors ask it
for \(\ell^p\), \(1\leq p<\infty\)
\cite[Problem~5.2, p.~73]{survey}. In 2002 Abramovich and Aliprantis
conjectured an affirmative answer on every Banach lattice of dimension
greater than two \cite[\S10.3, p.~398]{invitation}. Abramovich,
Aliprantis, Sirotkin and Troitsky stated the separable formulation
in 2005 \cite[Conjecture~1]{conjecture}.

We consider the Lebesgue space \(H=L^2([0,1],\C)\), ordered by its cone of
almost everywhere nonnegative functions. Recall that the smallest closed
\(T\)-invariant subspace containing a vector \(f\) is the closure of
\(\{p(T)f:p\in\C[z]\}\). When this closure is the whole space, \(f\) is
said to be \emph{cyclic} for \(T\). The closure is always separable,
being the closed linear span of \(f,Tf,T^2f,\ldots\). Thus on a
nonseparable space any nonzero vector already gives a nontrivial closed
invariant subspace.

\begin{theorem}\label{thm:main}
\leanref{PositiveInvariantSubspace.lean}{26}{positive_cyclic_contraction}
There is a positive contraction \(T\) on \(H\) of spectral radius zero
such that every nonzero vector of \(H\) is cyclic for \(T\).
\end{theorem}

The theorem gives a negative answer to the conjecture over either scalar
field. Indeed, every real function in \(H\) is the difference of its
positive and negative parts, so positivity of \(T\) implies that it
preserves \(L^2([0,1],\R)\). A closed invariant subspace \(M\) of this
restriction gives the complex invariant subspace \(M+iM\). This subspace
is closed by continuity of the real and imaginary parts. Its intersection
with \(L^2([0,1],\R)\) is \(M\), so the theorem forces \(M\) to be zero
or the whole real space.

On \(C(K,\R)\), with \(K\) compact Hausdorff, the adjoint of every
positive operator has a positive eigenfunctional. Its kernel is an
invariant hyperplane \cite[Theorem~6.3]{krein-rutman}. Abramovich,
Aliprantis and Burkinshaw showed that a nonscalar positive operator on
this space has a nontrivial closed subspace invariant under every
operator commuting with it \cite{krein-spaces}.

For a nonzero compact positive operator \(T\) of spectral radius zero,
de Pagter proved that \(T\) has a nontrivial closed invariant ideal
\cite{de-pagter}. In the proceedings of the 1990 Pasadena conference,
published in 1991, Abramovich, Aliprantis and Burkinshaw announced a
lattice version of Lomonosov's theorem \cite{pasadena}. In the full
paper they showed that the ideal can be chosen invariant under every
positive operator commuting with \(T\) \cite{spectral-radius}.
Their 1994 theorem gives a nontrivial closed invariant ideal whenever a
positive quasinilpotent operator dominates a nonzero compact operator
\cite{domination}. They also exhibited a positive operator which
commutes with no nonzero positive compact operator and still has a
nontrivial closed invariant subspace \cite{compact-friendly}.

Atzmon, Godefroy and Kalton used the exponential map to study positive
operators on separable infinite-dimensional real Banach lattices. They
obtained a nontrivial closed invariant subspace for \(T\) whenever a
single vector \(u\) and a constant \(C>0\) satisfy
\(\norm{p(T)}\leq C\norm{p(T)u}\) for
every polynomial \(p\) with nonnegative coefficients
\cite[Corollary~4]{atzmon-godefroy-kalton}. Kitover and Wickstead showed
that if \(S\) is the unilateral shift on \(\ell^2\), then \(S+S^*\) has
no nontrivial closed invariant sublattice
\cite[Example~3.5]{kitover-wickstead}. This operator is positive in the
coordinate order, and its spectral projections give nontrivial closed
invariant subspaces. On \(\ell^1\), Read constructed a quasinilpotent
operator for which every nonzero vector is cyclic \cite{read}. Troitsky
proved that replacing each entry of its matrix by its absolute value
produces an operator with a positive eigenvector \cite{troitsky}.
Sirotkin constructed an operator on \(\ell^1\) with just one negative
matrix entry and no nontrivial closed invariant subspace \cite{sirotkin}.

Abramovich, Aliprantis and Burkinshaw proved that on \(\ell^p\),
\(1\leq p<\infty\), with its coordinate order, a positive operator \(T\)
has a nontrivial closed invariant subspace whenever
\(\lim_{k\to\infty}\norm{T^ku}^{1/k}=0\) for some nonzero \(u\geq0\)
\cite{atomic}. They also proved that a quasinilpotent operator positive
with respect to a Schauder basis has a nontrivial closed invariant
subspace \cite{basis}. On \(\ell^p\), when \(r(T)=0\), their argument
in terms of cycles \cite{cycles} can be seen directly from the matrix of \(T\).

Write \(T=(t_{ij})\) in the coordinate basis and form a directed graph
on \(\mathbb N\) by drawing an arrow \(j\to i\) of weight \(t_{ij}\)
whenever \(t_{ij}>0\). By matrix multiplication, \((T^m)_{ij}\) is the
sum over all directed walks of length \(m\) from \(j\) to \(i\), each
walk contributing the product of its edge weights. If a cycle of length
\(k\) through \(j\) has weight \(c\), traversing it \(n\) times gives
a walk from \(j\) back to \(j\) of length \(kn\) and weight \(c^n\).
All summands are nonnegative, so \(\norm{T^{kn}}\geq (T^{kn})_{jj}\geq c^n\).
The spectral radius formula would then give \(r(T)\geq c^{1/k}>0\).
Thus, given an arrow \(j\to i\), there is no path back from \(i\) to
\(j\). Let \(A\) consist of \(i\) and the vertices reachable from \(i\).
Then the closed span of \(\{e_r:r\in A\}\) is an invariant ideal
containing \(e_i\) and missing \(e_j\). If there are no arrows, \(T=0\).

On \(L^2[0,1]\) a closed ideal consists of all functions supported on a
fixed measurable set, up to null sets. Schaefer constructed a positive
quasinilpotent operator on this lattice with only the trivial invariant
closed ideals \cite{schaefer}. The conjecture also concerns subspaces
such as the hyperplane of functions of integral zero. This hyperplane
contains no nonzero ideal, since membership of \(f\) in such an ideal
would imply \(\int_0^1\lvert f\rvert=0\).

Our starting point is the construction in \cite{hilbert} of a Hilbert
space operator without nontrivial closed invariant subspaces. C. Badea
explains further this construction and in particular the coupling of certain 
finite blocks showing how to choose an
approximation rate to make the limit quasinilpotent \cite[\S\S2, 8]{badea}.
The original construction couples copies of a nilpotent matrix \(t\) of
order \(d\) to form a new matrix \(S\). One coordinate compression of
\(S^d\) is
\(-\varepsilon t\) for some \(\varepsilon>0\)
\cite[Lemma~3.2]{hilbert}. If \(t\) is positive and nonzero, this identity
precludes positivity of \(S\) in the coordinate order.
Proposition~\ref{prop:step} uses a companion matrix with nonnegative
entries to distinguish two copies of the old space. The two copies of
each coordinate will become the two halves of an interval in \(L^2[0,1]\).

To prove cyclicity it suffices, given unit vectors \(f,g\in H\), to
find a polynomial \(q\) with \(\operatorname{Re}\ip{q(T)f}{g}>0\).
Indeed, if the polynomial orbit of \(f\) had proper closure, one could
take \(g\) orthogonal to that closure. We shall first obtain such a
pairing for vectors with prescribed components in the two distinguished
copies. Bisection will allow us to use these finite-dimensional estimates
for an arbitrary pair of functions.

\subsection{Declaration on AI use}

We used GPT-6.2 Astra to obtain Theorem~\ref{thm:main} and to formalize
its proof in Lean. The formalization is available in the
\href{\leanrepo}{public GitHub repository}.
The links marked \(\forall\) beside the numbered statements lead to their Lean declarations.
We regard the written proof and its formalization as raw data for the
mathematical community to study and interpret. We are organizing an
\href{\leanrepo\#manuscript-and-reading-seminar}{online learning seminar}
in which participants will work through the
construction together and present the proof in detail. Feel free to contact the author if you are interested in joining.

\section{Polynomials on two copies of a nilpotent matrix}

Fix a nilpotent \(d\times d\) matrix \(t\) acting on \(\C^d\), so
\(t^d=0\). In the induction we take \(t=t_n\), the matrix from which
we construct \(t_{n+1}\). The direct sum \(t\oplus t\) acts on
\(\C^d\oplus\C^d\) by \((u,v)\mapsto(tu,tv)\), so
\(p(t\oplus t)=p(t)\oplus p(t)\) for every polynomial \(p\).
To prescribe the actions on the copies independently, we enlarge the
second copy before coupling it to the first. The enlargement is chosen
so that a single polynomial vanishes on the isolated copy and recovers
\(t\) on each copy in the enlarged summand.

\begin{lemma}\label{lem:companion}
\leanref{PositiveInvariantSubspace/Finite.lean}{293}{companion_polynomial}
Let \(t\) be an operator on \(\C^d\) with \(t^d=0\), and put
\(m=\max\{2,d\}\). For \(\eta>0\) define the operator \(B_\eta\)
on the orthogonal sum \((\C^d)^m\) by
\[
 B_\eta(v_0,\ldots,v_{m-1})
   =(t v_0+\eta t v_{m-1},\,\eta v_0,\ldots,\eta v_{m-2}).
\]
There is a polynomial \(h_\eta\), divisible by \(z^m\), such that
\[
        h_\eta(t)=0,\qquad h_\eta(B_\eta)=\diag(t,\ldots,t).
\]
\end{lemma}

\begin{proof}
Write \(X=\diag(t,\ldots,t)\). The entries of the block matrix \(B_\eta\)
belong to the commutative unital algebra \(\C[t]\). In the determinant
of \(zI-B_\eta\) the diagonal contributes \(z^{m-1}(z-t)\). The only
other term comes from following the \(m\) copies in cyclic order.
Each step carries a factor \(\eta\), and the return to copy \(0\)
also applies \(t\), giving the term \(-\eta^m t\).
By Cayley--Hamilton,
\begin{equation}\label{eq:companion}
              B_\eta^m=X(B_\eta^{m-1}+\eta^m I).
\end{equation}
Since \(X^d=0\) and \(X\) commutes with \(B_\eta\), we have \(B_\eta^{md}=0\).
In particular \(B_\eta^{m-1}+\eta^m I\) has an inverse \(g_\eta(B_\eta)\)
given by a finite geometric series. Taking \(h_\eta(z)=z^m g_\eta(z)\)
in \eqref{eq:companion} gives \(h_\eta(B_\eta)=X\), while \(t^m=0\)
gives \(h_\eta(t)=0\).
\end{proof}

We equip \(\C^d\) with its Euclidean norm and its coordinate order.
We shall use entrywise nonnegative matrices \(t\) that are strictly lower
triangular and satisfy \(t_{i+1,i}>0\) for \(1\leq i<d\). The zero matrix
in dimension one is included. If \(r\) is the first nonzero coordinate
of \(v\), then \((tv)_{r+1}=t_{r+1,r}v_r\) when \(r<d\), and all
earlier coordinates of \(tv\) vanish. Thus the vectors
\(t^2v,t^3v,\ldots,t^{d-r}v\) have their first nonzero coordinates
successively in positions \(r+2,\ldots,d\). They form a triangular
basis of the coordinate tail, giving
\begin{equation}\label{eq:tail-space}
 t^2\C[t]v=\spanop\{e_{r+2},\ldots,e_d\},
\end{equation}
where an empty span is \(\{0\}\). Applied to \(e_1\), the same observation
shows that \(t\) has minimal polynomial \(z^d\).

Denote the unit ball of \(t^2\C[t]\) in the operator norm by \(\Iu(t)\).
We shall first approximate \(t^2\) on each copy separately. To pass to
\(t^2p(t)\) we need an estimate uniform on \(\Iu(t)\).
Reduction modulo \(z^d\) gives each \(A\in\Iu(t)\) a unique representing
polynomial \(q_A\) of degree \(<d\) divisible by \(z^2\). Write
\(q_A(z)=z^2p_A(z)\), with \(p_0=0\). The coefficients of \(p_A\)
depend linearly on \(A\) and are bounded on the compact set \(\Iu(t)\).
For contractions \(U,V\) on the same Hilbert space, telescoping gives
\(\norm{U^j-V^j}\leq j\norm{U-V}\). Summing over the coefficients
therefore gives a constant \(L(t)\geq1\) such that
\begin{equation}\label{eq:polynomials}
\begin{aligned}
 \norm{p_A(U)}&\leq L(t),\\
 \max\{\norm{p_A(U)-p_A(V)},\norm{q_A(U)-q_A(V)}\}
      &\leq L(t)\norm{U-V} \qquad(A\in\Iu(t)).
\end{aligned}
\end{equation}

For two disjoint sets of \(d\) coordinates in \(\C^{d'}\), let
\(J_-,J_+\colon\C^d\to\C^{d'}\) be the corresponding inclusions.
We write
\[
 D(A_-,A_+)=J_-A_-J_-^*+J_+A_+J_+^*,\qquad \alpha(A)=D(A,A).
\]
The norm of \(D(A_-,A_+)\) is \(\max\{\norm{A_-},\norm{A_+}\}\).
The following proposition is the inductive step.

\begin{proposition}\label{prop:step}
\leanref{PositiveInvariantSubspace/Step.lean}{985}{two_copies_step}
Let \(t\) have the triangular form above and \(\norm{t}<1\). Given
\(\delta,\gamma>0\), there exist a dimension \(d'\), two disjoint
coordinate inclusions \(J_\pm\colon\C^d\to\C^{d'}\), a nonnegative
matrix \(S\) on \(\C^{d'}\) of the same triangular form in some ordering
of its coordinates, and a number \(\mu>0\) with the following properties.
\begin{enumerate}
\item \(\norm{S}<1\) and \(\norm{S-\alpha(t)}\leq\delta\).
\item For each \(A_-,A_+\in\Iu(t)\) there is \(G\in\Iu(S)\) such that
      \(\norm{G-D(A_-,A_+)}\leq\gamma\).
\item If \(\norm v,\norm w\leq2\) and
      \(\norm{J_-^*v},\norm{J_+^*w}\geq1/4\), some \(A\in\Iu(S)\)
      satisfies \(\operatorname{Re}\ip{Av}{w}\geq\mu\).
\end{enumerate}
\end{proposition}

We shall apply (iii) to many pairs \(v,w\) at the same level. Each pair
may require its own \(A\). Part (ii) will combine these choices, two at
a time, into one polynomial at a later level.

\begin{proof}
With \(m\) as in Lemma~\ref{lem:companion}, take \(d'=d+1+md\) and
write \(\C^{d'}=\C^d\oplus\C\oplus(\C^d)^m\). Let \(J_-\) be the
inclusion of the first summand and \(J_+\) the inclusion of copy \(0\)
in \((\C^d)^m\). Put \(x=\alpha(t)\) and
\[
 U_\eta=t\oplus0\oplus B_\eta,\qquad
 Y=0\oplus0\oplus\diag(t,\ldots,t).
\]
We have \(h_\eta(U_\eta)=Y\). Also \(\norm{U_\eta-x}\leq\eta\), since the
coefficient of \(\eta\) in \(B_\eta\) sends \((v_j)_j\) to
\((tv_{m-1},v_0,\ldots,v_{m-2})\). On the summand \((\C^d)^m\), \(Y\)
acts as \(t\) in every copy and \(x\) acts as \(t\) only in copy \(0\),
vanishing on the others. Since \(Y\) vanishes on the range of \(J_-\), we have
\[
                     xY=D(0,t^2),\qquad x^2-xY=D(t^2,0).
\]

Order the basis by taking first the \(d\) coordinates of the first summand,
then the single coordinate of \(\C\), and finally those of \((\C^d)^m\) in the
lexicographic order of \((i,j)\), with \(i\) the coordinate in \(\C^d\)
and \(j\) the copy. All entries of \(U_\eta\) are nonnegative, and each
nonzero entry lies strictly below the diagonal. Moving to the next copy
increases \(j\) at fixed \(i\), and applying \(t\) increases \(i\),
even on the return from copy \(m-1\) to copy \(0\).
Let \(F\) be the forward shift in
this ordered basis, sending the last basis vector to zero. For
\(0<\kappa\leq\eta\) put \(S=U_\eta+\kappa F\). The first subdiagonal of
\(S\) is strictly positive and \(\norm{S-x}\leq2\eta\).

Choose \(\eta\) so small that \(2\eta<\min\{\delta,1-\norm t\}\) and
\(28L(t)\eta\leq\gamma\). With this \(\eta\) fixed, choose
\(\kappa>0\) small enough that \(\kappa\leq\eta\) and
\(\norm{h_\eta(S)-Y}\leq\eta\). The coefficients of \(h_\eta\) may
grow as \(\eta\) decreases. Choosing \(\kappa\) last allows us to use
continuity of a single polynomial at \(U_\eta\). In particular (i) holds.

Set \(W_+=S h_\eta(S)\) and \(W_-=S^2-W_+\). Since \(z^m\) divides
\(h_\eta\) and \(m\geq2\), both belong to \(S^2\C[S]\). We are free
to use complex coefficients in these polynomials, since positivity is
a condition on \(S\) itself. As \(\norm Y\leq1\),
\begin{align*}
 \norm{W_+-D(0,t^2)}
 &\leq \norm S\,\norm{h_\eta(S)-Y}+\norm{S-x}\,\norm Y \leq 3\eta,\\
 \norm{W_--D(t^2,0)}
 &\leq \norm{S^2-x^2}+3\eta \leq 7\eta .
\end{align*}
For \(A_\pm\in\Iu(t)\), put \(G_0=p_{A_-}(S)W_-+p_{A_+}(S)W_+\).
Replacing \(W_-\) and \(W_+\) by \(D(t^2,0)\) and \(D(0,t^2)\),
respectively, changes \(G_0\) by at most \(10L(t)\eta\). Replacing
each \(p_{A_\pm}(S)\) by \(p_{A_\pm}(x)\) then contributes at most
\(4L(t)\eta\) in total, by \eqref{eq:polynomials}. The resulting operator
is \(D(A_-,A_+)\), since \(p_{A_\pm}(t)t^2=A_\pm\) on the
corresponding copy. This operator is a contraction, so the excess of
\(\norm{G_0}\) over \(1\), if any, is at most \(14L(t)\eta\).
Normalizing \(G_0\) moves it by exactly this excess. Hence
\[
          G=\frac{G_0}{\max\{1,\norm{G_0}\}}\in\Iu(S),\qquad
          \norm{G-D(A_-,A_+)}\leq28L(t)\eta .
\]
This proves (ii).

For (iii), \(J_-^*v\ne0\) places the first nonzero coordinate \(r\) of
\(v\) among the first \(d\). Because of the extra scalar coordinate,
the range of \(J_+\) is supported on indices at least \(d+2\).
By \eqref{eq:tail-space} applied to
\(S\), there is \(A_0\in S^2\C[S]\) with \(A_0v=J_+J_+^*w\). Thus
\(\ip{A_0v}{w}=\norm{J_+^*w}^2>0\). After normalizing \(A_0\), it follows
that
\[
           (v,w)\longmapsto
           \max_{A\in\Iu(S)}\operatorname{Re}\ip{Av}{w}
\]
is strictly positive on the compact set of pairs in (iii). The maximum
is continuous, since it is taken over a compact set of contractions.
Its minimum on these pairs is the required \(\mu\).
\end{proof}

\section{The operator on the Lebesgue lattice}

Start with \(d_0=1\), \(t_0=0\) on \(\C\), \(\mu_0=1\) and \(\delta_0=1/2\).
Suppose that \(d_n\), the matrix \(t_n\) on \(\C^{d_n}\) and \(\mu_n\)
have been defined, and set \(L_n=L(t_n)\). Put
\(\gamma_{n+1}=2^{-n-4}\min_{0\leq j\leq n}\mu_j\).
Choose \(0<\delta_{n+1}\leq\delta_n/2\) so that
\begin{equation}\label{eq:rates}
        2L_n\delta_{n+1}\leq\gamma_{n+1},\qquad
        2d_n\delta_{n+1}\leq2^{-(n+1)d_n}.
\end{equation}
Both \(L_n\) and \(d_n\) are known when \(\delta_{n+1}\) is chosen.
The first inequality will control the polynomials from level \(n\)
when evaluated at the limit operator. The second controls the power
with exponent \(d_n\), for which \(t_n^{d_n}=0\).
Proposition~\ref{prop:step}, with these two tolerances \(\delta_{n+1}\)
and \(\gamma_{n+1}\), gives \(d_{n+1},t_{n+1},\mu_{n+1}\).
For \(j>n\) we have \(\gamma_j\leq 2^{-j-3}\mu_n\), since \(\mu_n\)
is among the terms in the minimum. Summing the geometric series gives
\begin{equation}\label{eq:errors}
                  \sum_{j>n}\gamma_j\leq\mu_n/8 .
\end{equation}

Write \(J_{n+1,\pm}\) for the two inclusions in this step and
\(\alpha_{n+1}\) for the corresponding extension of operators. Regard
\(\C^{d_n}\) as a subspace of \(\C^{d_{n+1}}\) by the isometry
\begin{equation}\label{eq:embed}
             b\longmapsto (J_{n+1,-}b+J_{n+1,+}b)/\sqrt2 .
\end{equation}
This inclusion preserves lattice modulus. Each old unit vector has a
component of norm \(1/\sqrt2\) in both copies. Hence any two such
vectors meet the component bounds in Proposition~\ref{prop:step}(iii).
On this embedded copy, \(\alpha_{n+1}(A)\) acts as \(A\).

For an interval \(I\) of positive length write
\(e_I=|I|^{-1/2}\mathbf 1_I\). To realise the inclusions in \(H\),
identify \(1\in\C\) at level zero with \(e_{[0,1/2)}\).
At step \(k\geq1\), bisect each
old interval into a left and a right half. The normalized indicators of
these halves represent the two copies of its coordinate in \(\C^{d_k}\).
For the remaining coordinates use a partition of
\([1-2^{-k},1-2^{-(k+1)})\) into the requisite number of equal intervals.
If \(I_-,I_+\) are the halves of \(I\), then
\(e_I=(e_{I_-}+e_{I_+})/\sqrt2\), as required by \eqref{eq:embed}.
We thus identify \(\C^{d_n}\) with the span in \(H\) of the normalized
indicators at level \(n\).
Each interval introduced in this way is bisected at every subsequent
step, and their union has full measure. Dyadic step functions on each of
these intervals therefore lie in the union of the level spaces, which is dense
in \(H\). The orthogonal projection \(P_n\) onto \(\C^{d_n}\) averages over
the intervals at level \(n\) and vanishes off their union. In particular
\(P_n\) is positive and \(P_n\to I\) strongly.

To compare matrices at different levels we extend each of them to
all of \(H\). Given \(A\in\mathcal B(\C^{d_n})\), at level \(n+1\) we
let it act as \(A\) in the two distinguished copies and as zero on the
remaining coordinates. Repeating this extension gives operators of norm
\(\norm A\) which agree on the nested spaces by \eqref{eq:embed}.
They define a bounded operator on the dense union and hence an operator
\(\widehat A\) on \(H\) of the same norm.
When \(A\) has nonnegative entries, so does each finite extension.
For \(f\geq0\), the functions \(\widehat A P_k f\), \(k\geq n\), are
then nonnegative. Their limit \(\widehat A f\) belongs to the closed
positive cone of \(H\). Each \(\alpha_k\) is
multiplicative and sends the identity to the projection on the two
coordinate copies. Thus for every polynomial \(q\) with \(q(0)=0\),
\begin{equation}\label{eq:functional}
                      q(\widehat A)=\widehat{q(A)} .
\end{equation}

By Proposition~\ref{prop:step}(i),
\(\norm{\widehat t_{n+1}-\widehat t_n}\leq\delta_{n+1}\).
It follows that \((\widehat t_n)\) converges in norm to a positive
contraction \(T\) and that
\begin{equation}\label{eq:limit}
                     \norm{T-\widehat t_n}\leq2\delta_{n+1}.
\end{equation}
For \(A\in\Iu(t_n)\) we have \(q_A(0)=0\), so \eqref{eq:functional}
gives \(q_A(\widehat t_n)=\widehat A\). Replacing \(\widehat t_n\) by
\(T\) costs at most \(L_n\norm{T-\widehat t_n}\) by
\eqref{eq:polynomials}. Thus
\begin{equation}\label{eq:approx}
             \norm{q_A(T)-\widehat A}\leq2L_n\delta_{n+1}
                       \leq\gamma_{n+1}.
\end{equation}
Also \((\widehat t_n)^{d_n}=0\), so \eqref{eq:rates} and \eqref{eq:limit}
give \(\norm{T^{d_n}}\leq2d_n\delta_{n+1}\leq2^{-(n+1)d_n}\) by
telescoping. Taking \(d_n\)-th roots yields
\(r(T)\leq\norm{T^{d_n}}^{1/d_n}\leq2^{-(n+1)}\) for every \(n\),
so \(r(T)=0\).

\section{Cyclicity}

Fix \(1\leq n\leq N\). For each word
\(s=(s_{n+1},\ldots,s_N)\in\{-,+\}^{N-n}\), let
\[
              J_s=J_{N,s_N}\cdots J_{n+1,s_{n+1}}\colon \C^{d_n}\to\C^{d_N} .
\]
The empty word gives the identity on \(\C^{d_n}\). If \(I\) is a level \(n\)
interval, \(J_s e_I\) is the normalized indicator of the descendant obtained by
following the successive halves prescribed by \(s\). For instance,
\(s=(-,+)\) selects the right half of the left half of every such \(I\).
Distinct words give disjoint descendants, so the \(J_s\) have mutually
orthogonal ranges. Coordinates arising from intervals added after level
\(n\) are orthogonal to all these ranges. Iteration of \eqref{eq:embed}
identifies the inclusion of \(\C^{d_n}\) in \(\C^{d_N}\) with
\(2^{-(N-n)/2}\sum_s J_s\).

\begin{lemma}\label{lem:sum}
\leanref{PositiveInvariantSubspace/Cyclicity.lean}{143}{word_sum_approximation}
If \(A_s\in\Iu(t_n)\) for each \(s\in\{-,+\}^{N-n}\), there is
\(A\in\Iu(t_N)\) such that
\[
        \left\lVert A-\sum_s J_s A_s J_s^*\right\rVert
            \leq\sum_{j=n+1}^N\gamma_j .
\]
\end{lemma}

\begin{proof}
For \(N=n\) take the sole member of the family. For \(N>n\), group the
summands according to the last sign. Their sum is \(D(C_-,C_+)\) at
level \(N\), where \(C_-\) and \(C_+\) are sums of the indicated form at
level \(N-1\). By induction, each \(C_\pm\) is within
\(\sum_{j=n+1}^{N-1}\gamma_j\) of some \(A_\pm\in\Iu(t_{N-1})\).
Since the norm of \(D\) on a pair is the larger of the two norms, the
same bound holds for \(D(C_-,C_+)-D(A_-,A_+)\).
Proposition~\ref{prop:step}(ii) adds at most \(\gamma_N\).
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Fix unit vectors \(f,g\in H\). To find a polynomial \(q\) with
\(\operatorname{Re}\ip{q(T)f}{g}>0\), we use the averaging argument of
\cite[\S5]{hilbert}. To pass directly from a pairing of \(P_nf,P_ng\)
at level \(n\) to one of \(f,g\), we would need the two projection
errors to be small compared with \(\mu_n\). Increasing \(n\) improves
the projections and also changes \(\mu_n\). We therefore apply
Proposition~\ref{prop:step}(iii) at a fixed level and take the final
projections at a later one, as explained in
\cite[\S2e and Remark~7.4]{badea}.

Choose \(n\geq1\) such that \(a=P_{n-1}f\) and \(b=P_{n-1}g\) satisfy
\(\norm{f-a},\norm{g-b}\leq1/16\). Keep \(n\) fixed. For \(N\geq n\)
write \(v=P_Nf,\ w=P_Ng,\ k=N-n\), and put
\[
             v_s=2^{k/2}J_s^*v,\qquad w_s=2^{k/2}J_s^*w .
\]
Regard \(a\in\C^{d_{n-1}}\) as a vector in \(\C^{d_n}\) via \eqref{eq:embed}.
Its component in each of the \(2^k\) copies at level \(N\) is \(2^{-k/2}a\).
Thus the factor
\(2^{k/2}\) recovers \(a\) exactly. Since \(v-a=P_N(f-a)\),
orthogonality of the ranges gives
\[
 2^{-k}\sum_s\norm{v_s-a}^2
   =\sum_s\norm{J_s^*(v-a)}^2
   \leq\norm{v-a}^2\leq1/256 .
\]
The same estimate holds for \(w_s-b\). Thus the fraction of words for
which \(\norm{v_s-a}>1/4\) is at most \(1/16\), and likewise for
\(\norm{w_s-b}>1/4\). The two exceptional sets together account for
at most an eighth of the words. In particular, both errors are at most
\(1/4\) on at least half of them.

For each such word we have \(\norm{v_s},\norm{w_s}\leq5/4\). Also,
\(J_{n,-}^*a=a/\sqrt2\) and \(J_{n,+}^*b=b/\sqrt2\), so that
\[
 \min\{\norm{J_{n,-}^*v_s},\norm{J_{n,+}^*w_s}\}
       \geq \frac{15}{16\sqrt2}-\frac14>\frac14 .
\]
By Proposition~\ref{prop:step}(iii) we can choose \(A_s\in\Iu(t_n)\)
with \(\operatorname{Re}\ip{A_sv_s}{w_s}\geq\mu_n\).
Set \(A_s=0\) on the remaining words. The real parts on the chosen
words are all positive, so their contributions add without cancellation.
Thus
\[
 C_N=\sum_s J_s A_s J_s^*
 \quad\text{satisfies}\quad
 \operatorname{Re}\ip{C_Nv}{w}
    =2^{-k}\sum_s\operatorname{Re}\ip{A_sv_s}{w_s}\geq\mu_n/2 .
\]

The operators \(A_s\) were chosen separately for all \(2^k\) words.
Lemma~\ref{lem:sum} combines them into a single \(A_N\in\Iu(t_N)\)
at a cost of at most \(\gamma_j\) per level \(n<j\leq N\).
For \(q_N=q_{A_N}\), estimate~\eqref{eq:approx} gives
\(\norm{q_N(T)-\widehat A_N}\leq\gamma_{N+1}\). Moreover
\(\widehat A_Nv=A_Nv\) and \(\norm{\widehat A_N}\leq1\). It follows that
\[
  \operatorname{Re}\ip{q_N(T)f}{g}
   \geq \frac{\mu_n}{2}-\sum_{j=n+1}^{N+1}\gamma_j
                       -\norm{f-P_N f}-\norm{g-P_N g}.
\]
By \eqref{eq:errors}, the sum is at most \(\mu_n/8\) for every \(N\).
We may now take \(N\) so large that the two projection errors have sum
less than \(3\mu_n/8\). For this \(N\) the pairing is strictly positive.
Since \(g\) was arbitrary, the orthogonal complement of the polynomial
orbit of \(f\) is \(\{0\}\), and \(f\) is cyclic.
\end{proof}

\end{document}